\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor,etoolbox}
\usepackage[colorlinks=true,allcolors=blue!45!black]{hyperref}
\hypersetup{pdftitle={Universal Binomial Convolution and Composition for Polynomial Moment Sequences},pdfauthor={Christopher D. Long},pdfkeywords={Hankel matrices, total nonnegativity, moment sequences, binomial convolution}}
\allowdisplaybreaks
\newtheorem{thm}{Theorem}

\newtheorem{prop}[thm]{Proposition}

\makeatletter
\patchcmd{\@maketitle}{\null}{\relax}{}{}
\patchcmd{\@maketitle}{\vskip 2em}{\vskip 0pt}{}{}
\patchcmd{\@maketitle}{\vskip 1.5em}{\vskip .6em}{}{}
\patchcmd{\@maketitle}{\vskip 1em}{\vskip .35em}{}{}
\makeatother
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\newcommand{\dd}{\mathrm d}
\title{Universal Binomial Convolution and Composition for Polynomial Moment Sequences}
\author{Christopher D. Long}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We classify two operations preserving coefficientwise nonnegativity of every Hankel minor for all normalized polynomial moment inputs. The only universal binomial convolution factors are sequences of powers of a polynomial with nonnegative coefficients. Testing inputs in one indeterminate suffices. For an input exponential generating function $M$, the universal outer substitutions $F(M-1)$ are exactly those with $F(w)=1+cw$ and constant $0\le c\le1$. A shifted minor of order three detects failure of compound Poisson substitution at every positive rate.
\end{abstract}
\par\medskip
\section{Universal convolution factors}
Binomial convolution preserves numerical Stieltjes moment sequences by
addition of independent nonnegative random variables. This closure property goes back to
P\'olya and Szeg\H{o}, as discussed in \cite{Z19}. See also \cite[Corollary 4.3]{WZ}.
For polynomial sequences we can ask for every coefficient of every
Hankel minor to remain nonnegative. Even a fixed numerical convolution
factor faces a substantial restriction under this requirement.

Say $a$ is admissible if $a_0=1$, its entries are real polynomials, and every finite minor of $(a_{i+j})_{i,j\ge0}$ has nonnegative coefficients. With no variables, this is the classical Stieltjes moment condition for a probability measure \cite[Section 2.1]{S}.
\begin{thm}
Let $b_0=1$ and $b_n\in\R[\mathbf u]$. Then
\[
 (a*b)_n=\sum_{j=0}^n\binom nj a_j b_{n-j}
\]
is admissible for every admissible $a$ in independent variables if and only if $b_n=c^n$ for some polynomial $c$ with nonnegative coefficients. Testing inputs in one variable suffices.
\end{thm}
For the sufficiency direction, Zhu \cite{Z19} established preservation
of coefficientwise Hankel total positivity under the binomial transform
of a polynomial sequence. The converse here allows an arbitrary normalized
convolution factor.
Zhu \cite[Theorem 1.6]{Z} treats certain families acting on arbitrary numerical Stieltjes inputs, retaining the output intensity as a variable. Here the input parameters also remain indeterminates. Compare \cite[Proposition 4.1 and Theorem 4.5]{Z} for lifted families and fixed inner substitutions on numerical inputs.

We use two test parameters $x,t$ below. This suffices for the one-variable claim because any negative coefficient of a particular minor survives $t=x^B$ for $B$ larger than the degree of that minor in $x$. All input minors retain nonnegative coefficients under this substitution.

For sufficiency the Hankel matrix transforms as $H\mapsto LHL^{\mathsf T}$, where $L_{ij}=\binom ij c^{i-j}$ for $j\le i$, zero otherwise. Its minors are nonnegative multiples of powers of $c$ by total nonnegativity of Pascal's matrix. This last fact also follows by factoring the leading section indexed $0,\ldots,n$ into lower bidiagonal matrices with unit diagonals and ones on subdiagonal rows $k$ through $n$, applied successively for $k=1,\ldots,n$. Apply Cauchy--Binet.

For necessity take $a$ the point mass at zero. Then $b$ is admissible. Specialize its variables arbitrarily in the positive orthant. By the Stieltjes criterion the specialized $b$ has a representing probability measure $\nu$ on $[0,\infty)$. It suffices to show that $\nu$ is a point mass, since $b_n=b_1^n$ will then hold on an open set and $b_1$ already has nonnegative coefficients.

\section{Vandermonde integrals}
Write $\Delta(y)=\prod_{i<j}(y_j-y_i)$ and
\[
 D_m=\det(b_{i+j})_{0\le i,j<m}=\frac1{m!}\int\Delta(y)^2\,\dd\nu^m(y),\qquad D_0=1.
\]
The identity follows by expanding both determinants. Up to the support size $R$ (possibly infinite), $D_m>0$. Give a group of $m$ variables the probability law $\Delta(y)^2\dd\nu^m/(m!D_m)$ and denote their sum by $L_m$. Distinct groups will be independent.

Let $J$ represent multiplication by $y$ in the orthonormal polynomials with positive leading terms. Write $d_0,d_1,\ldots$ for its diagonal and $\sqrt{\beta_j}$ for its entry between positions $j-1$ and $j$. Set $\beta_0=0$ and $\beta_R=0$ for finite support. Orthogonality gives tridiagonality and comparison of leading terms gives
\[
 \beta_m=D_{m+1}D_{m-1}/D_m^2,
\]
since the monic squared norms are $D_{j+1}/D_j$ by Gram elimination.
With $\Pi_m$ projection onto the first $m$ coordinates,
\[
 \E L_m=\sum_{j<m}d_j,\qquad
 \operatorname{Var}L_m=\operatorname{tr}(\Pi_m J(I-\Pi_m)J\Pi_m)=\beta_m.
\]
Indeed, expand $\E e^{zL_m}$ formally through degree two. Using orthonormal polynomials in the Vandermonde gives the determinant of the first $m$ rows and columns of $I+zJ+z^2J^2/2+O(z^3)$. The first two derivatives of its logarithm give the formulas. At first order with $(y-\mu)^2$ the same calculation gives, when all $d_j=\mu$,
\[
 T_m:=\E\sum_{i=1}^m(y_i-\mu)^2=2\sum_{j=1}^{m-1}\beta_j+\beta_m.
\]

Suppose the input has atoms $x c_i$ of masses $w_i$. The leading Hankel determinant of order $N$ after convolution is the sum over multiplicities $\sum n_i=N$ of
\begin{equation}\label{groups}
 \Big(\prod_i w_i^{n_i}D_{n_i}\Big)\ \E
 \prod_{i<j}\prod_{p\le n_i,\,q\le n_j}
 \big[x(c_j-c_i)+y_{jq}-y_{ip}\big]^2.
\end{equation}
This follows by grouping samples in the integral identity. Within groups indices start at one. Terms with $n_i>R$ are zero.
For distinct fixed $c_i$ the cross product has degree $N^2-\sum_i n_i^2$. Divide it by its leading term and write $v=(y_{jq}-y_{ip})/(c_j-c_i)$ for each cross pair. The first two corrections in the expected product are
\[
 [x^{-1}]\colon\ 2\E\sum v,\qquad
 [x^{-2}]\colon\ 2\E\Big(\sum v\Big)^2-\E\sum v^2 .
\]
\section{Two atoms}
Use masses $p,1-p$ at $0,x$ for any fixed $0<p<1$. This input is admissible by scaling a real moment sequence. In order $2m+1$, $m+1\le R$, the highest degree and its first correction come only from group sizes $(m,m+1)$ and $(m+1,m)$. Their leading coefficients are proportional to $p^m(1-p)^{m+1}$ and $p^{m+1}(1-p)^m$. Their first relative corrections are opposite, the former equal to
$2(m\E L_{m+1}-(m+1)\E L_m)$. Nonnegativity for $p$ on both sides of $1/2$ forces this to vanish. Consequently $d_j=\mu=b_1$ throughout. Since $J$ is positive semidefinite, $\beta_j\le\mu^2$.

Now take order $2m$ and $p=1/2$. The balanced term contributes $4m^2\beta_m-2mT_m$ to the relative second correction since $\sum v$ is $m$ times the difference of two independent group sums. The two groups of sizes $m\pm1,m\mp1$ each contribute $\beta_m$ from their leading term. All others cost more than two degrees. Hence
\[
 (4m^2-2m+2)\beta_m\ \ge\ 4m\sum_{j<m}\beta_j.
\]
Here $\beta_R=0$ already accounts for the two absent unbalanced terms at $m=R$. If $2\le R<\infty$, taking $m=R$ gives a contradiction. For infinite support we have $\beta_m\ge m^{-1}\sum_{j<m}\beta_j$ and thus $\sum_{j\le m}\beta_j\ge(m+1)\beta_1/2$ by induction. In particular
\[
 0<L:=\liminf_{m\to\infty}\beta_m\le\mu^2.
\]

\section{Three atoms}
Assume infinite support. Use the moments at the first coordinate of
\[
 K=\begin{pmatrix}
 2x &x&0\\x&2x&\sqrt{xt}\\0&\sqrt{xt}&2x+t
 \end{pmatrix}.
\]
They are admissible in $x,t$. Indeed they count walks from zero back to zero in $2n$ steps at heights $0,\ldots,5$ with up weight one and successive down weights
\[
 2x,\quad x/2,\quad 3x/2,\quad 2t/3,\quad 2x+t/3.
\]
Pairing steps gives the indicated diagonal weights and the squares of the off-diagonal weights for matched crossings. Equivalently $K$ is the product of a lower bidiagonal matrix with its transpose using square roots of the odd and even weights on its diagonal and subdiagonal, respectively. For a Hankel minor use sources $(-2i,0)$ and sinks $(2j,0)$. The nonintersecting path lemma \cite{L,GV} applies since interlaced endpoints force a vertex intersection by parity. Only the identity matching survives.

Set $z=t/x$ for $x>0$. The three eigenvalues of $K/x$ near $1,2,3$ and their spectral weights are analytic in $z$ near zero by simplicity and the resolvent formula, as the characteristic polynomial and principal cofactors are polynomial in $z$. Outer masses start at $1/2$ each. The middle mass is $z+O(z^2)$. Indeed, for its unit eigenvector $(u,v,w)$ at eigenvalue $2+\delta$, the first two equations give $u=-\sqrt z\,w/(1-\delta^2)$ and $w^2\to1$.

Take $k=\lfloor m/2\rfloor$, $m\ge2$, $N=2m+k$, and extract $[t^k]$ of the leading Hankel determinant of order $N$. This amounts to taking $[z^k]$ and multiplying by $x^{-k}$. In \eqref{groups} the middle count is at most $k$. The largest possible degree $N^2-2m^2-k^2-k$ is attained at $(m,k,m)$. Lowering the middle count by $h\ge1$ costs at least $2(m-k)h+3h^2/2>2$ in degree by convexity of the sum of squares. With middle count $k$, only the leading masses and positions at $z=0$ are used, since $z^k$ is already supplied by the middle mass.

Relative to the leading coefficient, the second correction at $(m,k,m)$ is
\[
 (m+2k)^2\beta_m-(2k+m/2)T_m-2mT_k.
\]
Indeed, the middle group sum cancels from $\sum v$ and the two outer sums have coefficients $\pm(k+m/2)$. The outer pair is at distance two, so its contribution to $\E\sum v^2$ is $mT_m/2$. Each neighboring pair contributes $kT_m+mT_k$. The only other contributions are $(m\pm1,k,m\mp1)$, each worth $\beta_m/4$ since the distance-two exponent decreases by two. Thus
\[
 0\le \big((m+2k)^2+1/2\big)\beta_m-(2k+m/2)T_m-2mT_k.
\]
Take $m$ along a subsequence with $\beta_m\to L$. Since $\liminf T_j/j\ge2L$, the limsup of the right side divided by $m^2$ is at most $(4-3-2)L=-L<0$. This contradiction proves the theorem. \hfill$\square$

\paragraph{Scope.}
For example, a Poisson law of positive fixed mean cannot be a universal convolution factor here. Directly, the $3$ by $3$ leading determinant for a sum of that law and $x$ times a Bernoulli variable of parameter $p$ has cubic coefficient $-2\lambda p(1-p)(1-2p)$, where $\lambda$ is the Poisson mean. This follows from the cumulant formula $\kappa_2\kappa_4+2\kappa_2^3-\kappa_3^2$. Taking $0<p<1/2$ gives an obstruction already in order three.

\section{Other operations and explicit failures}
Write $M_a(z)=\sum a_n z^n/n!$ and $\mathcal B_\lambda(M)=\exp(\lambda(M-1))$ for the moment series of a compound Poisson sum. A probability distribution on the ordered points $0,1,1+x$ with constant nonnegative masses gives admissible moments. Indeed every Hankel minor is a sum over subsets of products of masses, squared Vandermondes and two Schur polynomials by Cauchy--Binet and the alternant formula. The nodes and their ordered differences have nonnegative coefficients.

\begin{prop}
The compound Poisson operation fails universal preservation, both with an indeterminate rate and at every fixed positive rate. This includes the conversion of moments used as cumulants to moments, and disproves universal preservation for the composition $M_a(M_b(z)-1)$. Any positive number of successive compound Poisson operations with independent rate variables also fails.
\end{prop}
\begin{proof}
Let a jump equal $1,1+x$ with probabilities $q=1-p,p$ respectively and let $m_n$ denote the moments after applying $\mathcal B_\lambda$. In $\det(m_{i+j+1})_{0\le i,j<3}$ the coefficient of $\lambda^4$ is
\[
 pq(1+x)x^2\!\!\sum_{(y,w)} w\,y(y-1)^2(y-1-x)^2,\quad
 (y,w)\in\{(2,q^2/2),(2+x,pq),(2+2x,p^2/2)\}.
\]
Indeed the shifted Vandermonde integral has the extra factor given by the product of the three observations. No observation can be zero, and the three must be distinct. Thus four jumps are necessary and at order four the two single jumps must differ. The displayed sum enumerates the third observation. Its full prefactor included, the $x^3$ coefficient is $pq(9p-1)$, equal to $-9/1000$ for $p=1/10$.

For a fixed rate $\lambda_0>0$, add mass $1-\epsilon$ at zero to the jump distribution, scaling its other masses by $\epsilon$. This replaces the rate by $\lambda_0\epsilon$, so the negative first nonzero coefficient gives a negative value of $[x^3]$ for small positive $\epsilon$. Rate one realizes the cumulant substitution. For composition use $M_a(z)=e^z$. For each extra outer rate variable take its cubic coefficient in the same shifted determinant. Because all entries are positive-index moments, they have zero constant term and their linear terms are the inner moments. This recovers exactly the previous determinant.
\end{proof}

\section{A classification for outer composition}
The rare-jump obstruction determines every universal outer series, even if its own coefficients are not assumed to be moments.
\begin{thm}
Let $F(w)=1+\sum_{j\ge1}f_j w^j/j!$ have real or real polynomial coefficients. The coefficients in exponential normalization of
\[
                        F(M_a(z)-1)
\]
are admissible for every admissible $a$ in independent variables if and only if $F(w)=1+cw$ for a real constant $0\le c\le1$.
\end{thm}
\begin{proof}
Specialize any coefficients of $F$ at positive parameter values. The output for the input point mass at one is a Stieltjes moment sequence with mean $f_1\ge0$. If $f_1=0$ it is the point mass at zero. Then $F(e^z-1)=1$ forces $F=1$. Suppose $f_1>0$.

Use an input with mass $\epsilon$ at one and $1-\epsilon$ at zero, where $0<\epsilon<1$ is numerical. The first three output moments are
\[
 m_1=\epsilon f_1,\quad m_2=\epsilon f_1+\epsilon^2 f_2,\quad
 m_3=\epsilon f_1+3\epsilon^2 f_2+\epsilon^3 f_3.
\]
The first possible term of $m_1m_3-m_2^2$ is $\epsilon^3 f_1 f_2$, hence $f_2\ge0$.

Next use mass $1-\epsilon$ at zero and the remaining mass distributed as the jump in the preceding proof. In the shifted determinant of size three the coefficient of $\epsilon^4 x^3$ is
\[
                         f_1^2 f_2\,pq(9p-1).
\]
Indeed the shifted moments have zero constant term in $\epsilon$, the degree-three determinant term vanishes by rank two, and the only possible orders in a degree-four contribution are $1,1,2$ in some order. The corresponding columns from the rate-one exponential calculation are scaled by $f_1,f_1,f_2$. Taking $p=1/10$ rules out $f_2>0$ by letting $\epsilon$ decrease to zero.

If $j\ge3$ is the first higher index with $f_j\ne0$, return to the input supported at zero and one. For any real polynomial $h$ vanishing at zero and one, the output expectation of $h^2$ is
\[
 \frac{f_j\epsilon^j}{j!}\sum_{i=0}^j(-1)^{j-i}\binom ji h(i)^2+O_h(\epsilon^{j+1}),
\]
by expanding $(e^z-1)^j$. Interpolate $h$ on $0,\ldots,j$ first as the indicator of $j$, then as the indicator of $j-1$. The required nonnegativity gives opposite signs for $f_j$, a contradiction.

The input concentrated at one now gives $0\le f_1\le1$ by variance. A real polynomial bounded throughout the positive orthant is constant, as seen on rays, so the classification holds before specialization. Conversely the output Hankel matrix is $cH_a+(1-c)e_0 e_0^{\mathsf T}$. Expansion in its corner proves admissibility.
\end{proof}

Finally if both $M(z)-1$ and its compositional inverse have admissible exponential coefficients after adding one, the positive linear coefficient and nonnegative higher coefficients force both series to be linear. This is impossible for admissible $M$ of positive mean by variance. These assertions leave preservation under arbitrary inner substitutions and general nonlinear maps as separate questions.

\smallskip
\noindent\textit{AI assistance.} ChatGPT assisted with proof development, literature searches, computational checks and writing.


\begin{thebibliography}{99}
\small
\bibitem{GV} I. Gessel and G. Viennot,
\href{https://doi.org/10.1016/0001-8708(85)90121-5}{Binomial determinants, paths, and hook length formulae},
Adv. Math. \textbf{58} (1985), 300--321.
\bibitem{L} B. Lindstr\"om, \href{https://doi.org/10.1112/blms/5.1.85}{On the vector representations of induced matroids},
Bull. London Math. Soc. \textbf{5} (1973), 85--90.
\bibitem{S} A. D. Sokal, \href{https://doi.org/10.1007/s00605-022-01687-0}{Total positivity of some polynomial matrices that enumerate labeled trees and forests I\@: forests of rooted labeled trees},
Monatsh. Math. \textbf{200} (2023), 389--452.
\bibitem{WZ} Y. Wang and B.-X. Zhu, \href{https://doi.org/10.1016/j.aam.2016.06.008}{Log-convex and Stieltjes moment sequences},
Adv. Appl. Math. \textbf{81} (2016), 115--127.
\bibitem{Z19} B.-X. Zhu,
\href{https://doi.org/10.1017/prm.2018.26}{Positivity and continued fractions from the binomial transformation},
Proc. Roy. Soc. Edinburgh Sect. A \textbf{149} (2019), 831--847.
\bibitem{Z} B.-X. Zhu, \emph{Coefficientwise Hankel-total positivity from a universal cumulant lifting}, \href{https://arxiv.org/abs/2611.01172}{arXiv:2611.01172} (2026).
\end{thebibliography}
\end{document}